\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,booktabs,hyperref,microtype}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdfauthor={Atsuo Sadahiro},pdftitle={Batch auxiliary information for Jacobi transfer recovery in vacuum plane waves}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cC}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\Qrec}{Q_{\mathrm{rec}}}

\title{Batch auxiliary information for Jacobi transfer recovery in vacuum plane waves}
\author{Atsuo Sadahiro}
\date{5 December 2026\\\small Preprint version 1.0.0}
\begin{document}
\maketitle
\begin{abstract}
For a calibrated class of classical vacuum plane waves, we study recovery of the exact transverse Jacobi transfer from uniform samples of a causal recorder of the shear primitive and a continuous batch of scalar area-radius observations. We prove that five suitably chosen scalar radius functionals are necessary and sufficient for cubic-order recovery when the recorder is available first. When the radius measurement map must be fixed independently of the recorder, the optimal asymptotic count for this accuracy is $\Theta(N^{1/4})$. The lower bound uses exact vacuum pulses with common recorder data, a sign-independent radius library and the classical Borsuk--Ulam theorem. The upper bound combines an error split derived from the focusing equation with dyadic details and sparse-vector sketches. Even full exact radius history leaves a minimax floor of order $N^{-3}+\eta$, where $\eta$ bounds deterministic recorder noise. We give normalized batch designs with per-value auxiliary error $\delta$ and worst error $O(N^{-3}+\eta+\delta)$, and a matching noise floor at exact recorder data under a fixed Lipschitz constraint. For an arbitrary predetermined budget $m$ we also obtain matching error bounds, including recorder and normalized auxiliary noise. Count optimality concerns continuous batches in a restricted mathematical model, not physical detector implementation or discontinuous sequential branching.
\end{abstract}

\section{Introduction and scope}
Exact plane-wave spacetimes provide a setting in which nonlinear observables can be expressed using transverse Jacobi propagators. Harte's optical observables \cite{Harte2015}, the persistent-observable analysis of Flanagan et al.\ \cite{Flanagan2020}, and the memory-tensor treatment of Harte et al.\ \cite{Harte2025} motivate the choice of target here. We do not claim the Jacobi transfer, memory effects, or noncommutative polarization dynamics themselves as new. The question is instead how much \emph{auxiliary radius information} is required when a specified shear recorder is sampled only finitely many times.

In particular, the Jacobi propagators $A,B$ of Harte et al.\ (2025, Secs.~II.2--II.3) correspond to the upper blocks of our transfer, and the derivatives to its lower blocks. Their finite memory-tensor representation concerns a given waveform; our information budget instead concerns what can be inferred from the specified incomplete recorder and radius observations. Adaptive and nonadaptive information have long been studied in optimal recovery \cite{Novak1995,Osipenko2019}; see also the survey \cite{KriegUllrich2026}. Our class is nonlinear and physically constrained: the radius is coupled quadratically to the shear. Two complementary tools, a topological collision argument \cite{Matousek2003} and multiresolution sparse sketches \cite{Alpert1993,Baraniuk2008}, are used to prove matching observation-count orders. Here we restrict the count problem to continuous batches. A companion draft investigates sequential selection; its recent topological inputs are not needed here. The present comparison with earlier work is targeted, not exhaustive; the manuscript does not assert priority. All field equations are those of assumed classical Einstein vacuum gravity.

\section{Calibrated physical class and information model}\label{sec:model}
Fix $0<R\leq 1/2$ and $\gamma>0$. Throughout, algorithms and selection rules are deterministic. An admissible pulse is a complex function $Q\in C^2[0,1]$ with $Q,Q',Q''=0$ at both endpoints and $\norm{Q''}_{L^2}\leq R$. It is extended by zero. All times and the oriented parallel screen are calibrated; a prime denotes the derivative in the same dimensionless affine null coordinate $u$. Set
\begin{equation}
 \begin{aligned}
 w&=Q', & \cC(z)&=\begin{pmatrix}\Re z&\Im z\\\Im z&-\Re z\end{pmatrix},\\
 F'&=\cC(w)F,\quad F(0)=I, & r''&=-|w|^2r,\quad (r(0),r'(0))=(1,0).
 \end{aligned}
 \label{eq:physical}
\end{equation}
We use Euclidean operator norms on matrices. Scalar function norms are on $[0,1]$ unless otherwise indicated. Constants denoted $C$ or $c$ can change from line to line; they depend only on $R,\gamma$ and fixed reference polynomials, not on $N$, auxiliary observation maps, or compatible pulses. Estimates in this convention are not claims of joint optimality in $R,\gamma$.

Since $|w|\leq R$, the radius stays positive: before a hypothetical first zero, $r''\leq0$, $r\leq1$, and $r\geq1-R^2u^2/2$. Thus on the whole interval $7/8\leq r\leq1$, $|r'|\leq R^2$, and $H=r'/r$ has $|H|,|H'|\leq2R^2$. Also $\det F=1$ and $\norm{F^{\pm1}}\leq e^R$. Write $L=rF$. Then $L'L^{-1}=HI+\cC(w)$ is symmetric, $L''L^{-1}$ is symmetric, and its trace is $2(r''/r+|w|^2)=0$. The Rosen metric $-2\dd u\dd v+\dd x^T L^T L\dd x$ is vacuum. In fact, put $G=L^TL$ and $B=L'L^{-1}$. Its only potentially nonzero Ricci component is
\[
 R_{uu}=-\tr(K')-\tr(K^2)=-\tr(B'+B^2)=-\tr(L''L^{-1}),
 \qquad K=\tfrac12 G^{-1}G'=L^{-1}BL.
\]
The first equality follows directly from the Christoffel symbols $\Gamma^a_{ub}=K^a_b$ and $\Gamma^v_{ab}=G'_{ab}/2$ (and symmetry in the lower indices). This calculation uses only the stated $C^2$ Rosen regularity. The screen with transverse coordinate components $L^{-1}$ is orthonormal and parallel along the central geodesic: $(L^{-1})\prime+K L^{-1}=0$. The transverse geodesic equation in affine $u$ is $(Gx')'=0$; writing its infinitesimal displacement in that screen as $J=L\,\delta x$ gives $J''=L''L^{-1}J$.

For later use, the exact transfer from $(J(0),J'(0))$ to $(J(1),J'(1))$ is
\begin{equation}
 \M(r,F)=\begin{pmatrix}rF&rF\Gamma\\r'F&r'F\Gamma+r^{-1}F^{-T}\end{pmatrix}_{u=1},\qquad
 \Gamma=\int_0^1 r^{-2}F^{-1}F^{-T}\dd u.\label{eq:M}
\end{equation}
Indeed $J=Lc$ reduces the Jacobi equation to $(L^TLc')'=0$, because $L^TL'$ is symmetric; $L(0)=I$, $L'(0)=0$, $w(1)=0$. In \eqref{eq:M} the integral $\Gamma$ is a matrix, not an endpoint value of the radius. This formula remains meaningful for a hybrid with a physical radius and a shear from a different admissible pulse, without asserting that the hybrid is vacuum.

The recorder is specified after shear reconstruction, not as a filter of raw curvature:
\begin{equation}
 V'=v=\gamma(Q-V),\qquad V(0)=0,\qquad Q=V+\gamma^{-1}V'.\label{eq:rec}
\end{equation}
At $u_i=i/N$ ($i=0,\ldots,N$, $N$ even) the observations are either $V$ alone or both $V$ and $v$. Each observed complex number has absolute error at most $\eta$, with $0\leq\eta\leq R$. Noise is deterministic worst-case, not RMS or a stochastic model. Auxiliary observations are real continuous functionals of the radius in the $C^1$ topology. A \emph{predetermined batch} is a jointly continuous map of the radius whose components may depend on $N,R,\gamma$, but not on recorder data. A \emph{record-dependent batch} is selected after the recorder data, with continuity of the entire radius-to-output map for each fixed record. In both batch cases the list is chosen before its own auxiliary outputs are acquired. The lower bounds also apply to a sequential implementation if its complete radius-to-output map is continuous. Sequential selection with a discontinuous complete transcript is outside the batch count results. We allow no observations of the final transfer or the final array orientation. Measurement cost counts real scalar values, not bits or time to acquire them.

The worst error of an estimator is the supremum of its operator-norm error over the class and allowed noise; minimax error is the infimum of worst errors over estimators. A feasible representative (any admissible pulse consistent with the data) provides an upper bound by the diameter of that feasible set. No algorithmic efficiency or continuity of this representative selection is assumed.

\begin{theorem}[Main results]\label{thm:main}
For the class and recorder just defined, with fixed $R,\gamma$:
\begin{enumerate}
\item With exact auxiliary data, five real radius observations in a record-dependent continuous batch suffice for worst error $O(N^{-3}+\eta)$. Fewer than five such observations cannot achieve uniform $O(N^{-3})$ even at $\eta=0$.
\item For predetermined continuous batches of real radius observations, the least asymptotic order of the number needed for uniform $O(N^{-3})$ at $\eta=0$ is $\Theta(N^{1/4})$. An explicit design in principle also gives $O(N^{-3}+\eta)$ when the sum of the absolute auxiliary measurement error bounds is $O(N^{-3}+\eta)$ in its stated normalization.
\item For either recorder protocol, even exact knowledge of the whole radius history cannot yield worst error smaller in order than $N^{-3}+\eta$. In particular the sufficient designs in (1) and (2), with exact side data, attain matching minimax error order.
\end{enumerate}
The count in (2) is asymptotic in the following uniform-guarantee sense: an $O(N^{1/4})$ family of designs exists, and every sequence of designs with worst error $O(N^{-3})$ must use $\Omega(N^{1/4})$ radius values. It is not an exact finite-$N$ optimum or a claim for arbitrary gravitational fields. Parts (1) and (2) do not assert these counts for discontinuously branching sequential rules.
\end{theorem}

\section{Recorder and transfer stability}\label{sec:stability}
\begin{lemma}[Compatible recorder pairs]\label{lem:rec}
For two pulses compatible with the same data write $f=V_1-V_2$, $q=Q_1-Q_2=f+f'/\gamma$ and $D_0=N^{-3}+\eta$. Then
\[
 \norm f_2\leq E:=32\gamma R N^{-3}+6\eta,\qquad
 \norm q_2\leq Q_b:=E+\gamma^{-1}(4\gamma R E^2)^{1/3}.
\]
In particular $E=O(D_0)$, $Q_b=O(D_0^{2/3})$. For paired data one can additionally use $\norm q_2\leq 2RN^{-2}+2(1+\gamma^{-1})\eta$.
For subsequent estimates define the protocol-specific bound
\[
 \Qrec=\begin{cases}
 Q_b,&V\text{ alone},\\
 \min\{Q_b,\,2RN^{-2}+2(1+\gamma^{-1})\eta\},&(V,v)\text{ paired}.
 \end{cases}
\]
Then $\norm q_2\leq\Qrec\leq Q_b$ in the applicable protocol. The symbol $Q_b$ retains its displayed definition; the downstream difference estimates use $\Qrec$.
\end{lemma}
\begin{proof}
$V''$ is convolution of $Q''$ with the causal kernel $\gamma e^{-\gamma t}$, since its initial value is zero. Young's inequality yields $\norm{f'''}_2\leq4\gamma R$. On each disjoint two-gap block interpolate $f$ through three uniform nodes by a quadratic. The real and imaginary residuals have three zeros, hence their first and second derivatives have zeros by Rolle's theorem. Integrating each derivative from one such zero gives $\norm{f-P}_2\leq (2/N)^3\norm{f'''}_2$ locally, and summing squares gives the global bound. The three normalized Lagrange polynomials have absolute values at most one, so the interpolant has modulus at most $6\eta$. At $u=0$, $f,f',f''=0$, and at $1$, $f'=-\gamma f$, $f''=-\gamma f'$. The endpoint terms in integration by parts for $\norm{f'}_2^2$ and $\norm{f''}_2^2$ are nonpositive. Cauchy--Schwarz implies $\norm{f'}_2^2\leq\norm f_2\norm{f''}_2$, $\norm{f''}_2^2\leq\norm{f'}_2\norm{f'''}_2$. These give the bound on $q$. For paired data the nodes of $q$ have modulus at most $2(1+1/\gamma)\eta$; use linear interpolation and two integrations from zeros as above. All estimates apply to the compatible pair rather than derivatives of the noisy samples.
\end{proof}

\begin{lemma}[Hybrid stability]\label{lem:hybrid}
For a fixed physical radius $r$ and a pair of recorder-compatible shears,
\[
 \norm{F_1(1)-F_2(1)}+\norm{\Gamma(r,F_1)-\Gamma(r,F_2)}\leq C(E+\eta).
\]
Thus, for a common compatible reference $F_*$ chosen from the recorder data, the transfer difference of two physical models is bounded by
\begin{equation}
 \begin{gathered}
 \norm{\M_1-\M_2}\leq C\left(D_0+|\delta r(1)|+|\delta r'(1)|+
 \norm{\int_0^1g S_*\dd u}\right),\\
 g=r_1^{-2}-r_2^{-2},\quad S_*=F_*^{-1}F_*^{-T}.\end{gathered}\label{eq:hybrid}
\end{equation}
\end{lemma}
\begin{proof}
Use $Q_\theta=Q_2+\theta q$ and $A=\cC(Q_\theta')$; denote its shear by $F$. For $P=F^{-1}\partial_\theta F$,
\[
 P(t)=F(t)^{-1}\cC(q(t))F(t)+\int_0^t D_s(q(s))\dd s,
 \qquad D_s(Z)=F(s)^{-1}[A(s),\cC(Z)]F(s).
\]
This is obtained by integrating $P'=F^{-1}\cC(q')F$ by parts. All factors and their inverses are uniformly bounded, and the derivative of the linear map $D_s$ has $L^2$ norm bounded by a constant, since $A'$ is bounded in $L^2$. The endpoint term at $t=1$ vanishes. Substituting $q=f+f'/\gamma$ and integrating by parts once more gives $\norm{\partial_\theta F(1)}\leq C E$: the boundary at $0$ is zero and $D_1=0$.

Put $S=F^{-1}F^{-T}$ and $J_s=\int_s^1r^{-2}S\dd t$. Then $\partial_\theta S=-PS-SP^T$ and hence
\[
 \partial_\theta\Gamma=\int_0^1 W_s(q(s))\dd s,\quad
 W_s(Z)=-2r(s)^{-2}F(s)^{-1}\cC(Z)F(s)^{-T}-D_s(Z)J_s-J_s D_s(Z)^T.
\]
Fubini is justified by bounded coefficients and the regularity of $Q_\theta$. The $W_s$ and their derivatives are bounded in $L^\infty$ and $L^2$, respectively, uniformly in $\theta$, from the bounds on $r,H,A,A'$ and $F^{\pm1}$. A second integration by parts gives $C(E+|f(1)|/\gamma)\leq C(E+\eta)$; here a terminal boundary term need not vanish. Integrate in $\theta$. The block formula \eqref{eq:M} is Lipschitz in the bounded endpoint matrices and radii ($r\geq7/8$); this proves the hybrid estimate. Replace each shear by the same $F_*$ while keeping its actual radius. The two hybrid transfers differ only through the endpoint radii and $\int g S_*$. The triangle inequality proves \eqref{eq:hybrid}.
\end{proof}

\begin{lemma}[Vacuum density split]\label{lem:split}
The difference $g$ in \eqref{eq:hybrid} can be written $g=a+s$ with
\begin{equation}
 \norm a_2\leq C E,\qquad \norm{s''}_1\leq C \Qrec,\qquad s\in W^{2,1}[0,1].\label{eq:split}
\end{equation}
Also $\norm{S_*}_\infty\leq C$ and $\norm{S_*''}_2\leq C$ (matrix operator norm).
\end{lemma}
\begin{proof}
Let $D=H_1-H_2$, $W=w_1+w_2$. The vacuum equation implies
\[
 D'+(H_1+H_2)D=-\Re(\overline W q').
\]
Put $J=D+\Re(\overline Wq)$. It satisfies an inhomogeneous first-order equation with zero initial data and forcing $\Re(\overline{W'+(H_1+H_2)W}q)$. The forcing has $L^1$ norm $\leq C\norm q_2\leq C\Qrec$ by Cauchy--Schwarz and the uniform coefficient bounds. Integrating with its bounded integrating factor yields $\norm J_\infty+\norm{J'}_1\leq C \Qrec$ and $\norm D_2\leq C \Qrec$. From the log-radius difference, $\norm g_\infty\leq C \Qrec$ and $g'=-2r_1^{-2}D-2H_2g$ gives $\norm{g'}_2\leq C \Qrec$. Set $b=2r_1^{-2}\overline W$; $\norm b_\infty+\norm{b'}_2\leq C$. Define
\[
 a(t)=\Re\left( b(t)f(t)/\gamma+\int_0^t (b-b'/\gamma)f\dd u\right),\qquad s=g-a.
\]
Then $\norm a_2\leq C E$, $a'=\Re(bq)$ and $s'=-2r_1^{-2}J-2H_2g$. Differentiating the last identity proves \eqref{eq:split}. Finally $S_*''=F_*^{-1}(4\cC(w_*)^2-2\cC(w_*'))F_*^{-T}$, so its $L^2$ norm is uniformly bounded. The split is a difference estimate, not a spectral separation of individual radius histories.
\end{proof}

\section{Five data-dependent values suffice}\label{sec:fiveupper}
Choose an admissible $Q_*$ from the recorder-compatible class before measuring any auxiliary radius values. Take the two endpoint values $r(1),r'(1)$ and the three independent entries of the symmetric matrix
\begin{equation}
 G_*(r)=\int_0^1 r^{-2}S_*\dd u.\label{eq:five}
\end{equation}
For every fixed record these are continuous functions of $r$ in the $C^1$ topology. The choice of $Q_*$ does not use the hidden radius. Identical exact data make the last three terms in \eqref{eq:hybrid} vanish. This proves the sufficient part of Theorem~\ref{thm:main}(1), including noisy recorder data. Errors of order $D_0$ in these five normalized quantities also preserve the upper order. This is an abstract two-stage protocol; the ability to acquire the required weighted integrals after selecting a reference is assumed, not implemented. The five outputs are $r(1)$, $r'(1)$ and three weighted history integrals; they are not five point samples of $r$.

\section{Predetermined multiresolution design}\label{sec:sketch}
The design here does not use $F_*$ when choosing the weights. It uses only its regularity in the analysis of the resulting feasible diameter.
\begin{lemma}[Dyadic coefficients]\label{lem:dyadic}
Let $P_j$ be the orthogonal $L^2$ projection onto functions affine on each of $2^j$ dyadic cells, with no continuity restriction, and let $d_j u$ be the orthonormal coefficient vector of $(P_{j+1}-P_j)u$. For $\Delta=2^{-j}$,
\[
 \norm{d_j s}_1\leq 2\Delta^{3/2}\norm{s''}_1,
 \qquad \norm{d_j T}_2\leq \Delta^2\norm{T''}_2/8.
\]
Here $s\in W^{2,1}$ and $T\in H^2$ are real functions.
\end{lemma}
\begin{proof}
On each cell the two detail functions are obtained from $e(t)=|t|-1/2$ and $o(t)=\operatorname{sgn}(t)-3t/2$ on the reference $t=2u-1$, normalized with respect to $\dd u$. Their squared norms are $1/12,1/4$ and they have zero constant and linear moments and are orthogonal by parity. Rescale to the physical cell by $\Delta^{-1/2}$. Subtract an affine Taylor polynomial of $s$; its residual sup norm is at most $\Delta$ times the cell $L^1$ norm of $s''$. Each detail has $L^1$ norm $\leq\sqrt\Delta$, giving the first bound. For the second, the error of endpoint affine interpolation of $T$ is the Dirichlet Green operator applied to $-T''$; the positive Green kernel has both marginal integrals $\leq\Delta^2/8$. The $L^2$ operator norm is bounded by that number by weighted Cauchy--Schwarz. Orthogonal projection cannot have larger error. The detail projection annihilates affine functions. Sum the squared estimates over cells. Nested dyadic step functions are dense in $L^2$, so the orthogonal decomposition is complete.
\end{proof}

\begin{lemma}[Sparse sketches]\label{lem:cs}
For integers $1\leq t\leq n$, there exists a real $k\times n$ matrix $A$ with $k=n$ or $k=\lceil256t\log(34en/t)\rceil$ and
\[
 \tfrac12\norm x_2\leq\norm{Ax}_2\leq2\norm x_2\quad (x\text{ supported on at most }t\text{ coordinates}).
\]
Such a matrix can be chosen rational. Extra zero rows may be appended if a larger row budget is prescribed. For every vector $x$,
\begin{equation}
 \norm x_2\leq2\norm{Ax}_2+5\norm x_1/\sqrt t,
 \qquad \norm A\leq2\sqrt n.\label{eq:sketch}
\end{equation}
\end{lemma}
\begin{proof}
The identity suffices for $k=n$. Otherwise take independent Gaussian entries of variance $1/k$. For a fixed unit vector, the chi-square moment-generating function and Chernoff's inequality give probability $\leq2e^{-k/128}$ of a squared-norm error exceeding $1/4$. For clarity, for $\delta=1/4$ the exponents are $k(\delta-\log(1+\delta))/2$ and $k(-\delta-\log(1-\delta))/2$, both at least $k/128$. A $1/8$-net of the unit sphere in a fixed $t$-coordinate subspace has at most $17^t$ points by packing balls. There are at most $(en/t)^t$ such supports. The union bound is $2(17en/t)^te^{-k/128}<1$. For any support $I$, approximation of the extremal quadratic form of $A_I^TA_I-I$ by a net point loses at most $2/8$ times its norm. Therefore the error norm is at most $1/3$ on all supports; this has strict slack relative to the desired constants. A sufficiently close rational perturbation retains the inequalities. Sort the coordinates of $x$ by decreasing modulus into blocks of length $t$. The sum of the $L^2$ norms after the first block is at most $\norm x_1/\sqrt t$, since each next block is bounded by the previous block's $L^1$ norm divided by $\sqrt t$. Apply the two sparse bounds and the triangle inequality to obtain \eqref{eq:sketch}. Each column has norm at most two, giving the last bound. This is a standard type of concentration/net argument \cite{Baraniuk2008}; it does not require efficient search for the matrix.
\end{proof}

\begin{proof}[Predetermined upper bound in Theorem~\ref{thm:main}]
Let $b=2^J$ be the smallest dyadic integer with $b^4\geq N$, and $L=\lceil J/7\rceil$. Measure all $2b$ coarse coefficients of $\rho=r^{-2}$ at level $J$. For $j=J+l$, $0\leq l<L$, the detail dimension is $n_j=2b2^l$. Let $t_l=b2^{-l}$, an integer, and choose a matrix with $k_l=\min(n_j,2048t_l(l+1))$ rows satisfying Lemma~\ref{lem:cs} (identity when equal to $n_j$). This many rows suffice because $\log(34en_j/t_l)=\log(68e)+l\log4<8(l+1)$. Measure $A_l d_j\rho$. Include the two endpoint radius values. All are fixed continuous radius functionals; the piecewise affine weights need not be continuous in time. Their total number is
\[
 2+2b+\sum_{l<L}k_l\leq2+8194b=O(N^{1/4}),
\]
using $\sum_{l\geq0}(l+1)2^{-l}=4$. This is an existence design: one may select rational sketch matrices before data by exhaustive rational enumeration and exact tests on all supports, not an efficient large-matrix construction.

For compatible pulses, let $g=a+s$ as in Lemma~\ref{lem:split}. For a fixed unit screen vector $u_0$, set $T=u_0^T S_*u_0$. Its $L^\infty$ and $H^2$ bounds needed in Lemma~\ref{lem:dyadic} are uniform in $u_0$. Let $\Xi$ be the sum of all absolute error bounds in the raw coarse and sketch coefficients (and undo any known rescaling). With level shares $\Xi_l$, we have $\norm{A_l d_jg}_2\leq2\Xi_l$. On measured levels, \eqref{eq:sketch} gives
\[
 \norm{d_jg}_2\leq(1+4\sqrt{n_j})\norm{d_ja}_2+4\Xi_l+5\norm{d_js}_1/\sqrt{t_l}.
\]
By Lemmas~\ref{lem:split} and \ref{lem:dyadic}, the sum of the products of the last smooth term and $\norm{d_jT}_2$ is at most
\[
 C \Qrec\sum_{l<L}(b2^l)^{-7/2}(b2^{-l})^{-1/2}
 \leq C \Qrec b^{-4}\sum_{l\geq0}2^{-3l}.
\]
On unmeasured levels $l\geq L$ use $\norm{d_jg}_2\leq\norm{d_ja}_2+\norm{d_js}_1$. The smooth tail is at most $C \Qrec b^{-7/2}2^{-7L/2}\leq C \Qrec b^{-4}$ by $7L\geq J$. The entire contribution of $a$ is at most $C\norm a_2$, because $\sum_{l\geq0}(b2^l)^{-2}(1+4\sqrt{2b2^l})$ is bounded. The coarse pairing and measured-level noise contribute $C\Xi$ by the same orthogonal decomposition. Thus
\begin{equation}
 \norm{\int g S_*\dd u}\leq C(E+\Qrec b^{-4}+\Xi).\label{eq:upper}
\end{equation}
The scalar pairing bounds imply the matrix bound because the integral is symmetric and all unit vectors are allowed. Inserting \eqref{eq:upper} into \eqref{eq:hybrid}, and using $b^4\geq N$, $\Qrec=O(D_0^{2/3})$, $D_0\geq N^{-3}$, gives $\Qrec/b^4=O(D_0)$. Endpoint errors bounded in sum by $O(D_0)$ and $\Xi=O(D_0)$ preserve the stated rate. No assumption of exact sparsity of a physical radius has been used.
\end{proof}

\section{Exact hidden waves and averaging}\label{sec:hidden}
We develop a construction used for the two lower bounds. Let $p(t)=t^4(1-t)^4$ and $P(t)=10t^3-15t^4+6t^5$ on $[0,1]$. Put
\[
 M_1=\int_0^1(p')^2\dd t=4/45045,\quad M_2=\int_0^1(p'')^2\dd t=24/5005,\quad \int_0^1p\dd t=1/630.
\]
Choose positive $c_0=c_0(R,\gamma)$ sufficiently small that the added pulses below have second-derivative norm at most $R/2$. This is possible uniformly since $p,p',p'',p'''$ are bounded polynomials. Let $A=c_0^2M_2$. On a fine cell of length $h=1/N$ in a constant-shear-primitive plateau, prescribe an additional recorder
\begin{equation}
 V_h=c_0\gamma h^3\sqrt{s_j}\,p(t),\qquad q_h=V_h+V_h'/\gamma=c_0 h^2\sqrt{s_j}(p'+\gamma h p),\label{eq:hidden}
\end{equation}
where $t$ is the normalized cell coordinate and $3/4\leq s_j\leq5/4$. Use zero outside the selected cells. The formula gives the exact causal recorder of $q_h$, by uniqueness in \eqref{eq:rec}. Derivatives of $p$ through order three vanish at both ends. Thus the zero-extended $q_h$ is $C^2$, its first two derivatives vanish at cell ends, and both recorder channels vanish at every sampling node. The added shear is real, its integrated shear on each cell vanishes, and the derivative norm is uniformly bounded as claimed. For a background $Q_*$ which is constant on these plateaus, the exact focusing energy is
\begin{equation}
 e_h=|Q_*'|^2+h^2 c_0^2 s_j(p''+\gamma h p')^2.\label{eq:energy}
\end{equation}
The second term is zero off the selected cells. The background derivative is zero on those cells; hence there is no cross term. The exact mean of the polynomial in parentheses squared is $M_2+\gamma^2h^2 M_1$ because $\int p'p''=0$.

The following elementary averaging observation will also be used when the number of plateaus grows. With $e_*=|Q_*'|^2$, background radius $r_*$, and $s_j=s_x(u_j^{\rm mid})$ from a bounded continuous piecewise Lipschitz profile on the plateaus, $\norm{r_{h,x}-r_*}_\infty=O(h^2)$ uniformly. This follows by subtraction of the Volterra equations $r=1-\int_0^u(u-v)e(v)r(v)\dd v$: the $e_*$ integral is bounded by $R^2\leq1/4$ and the energy perturbation is $O(h^2)$ pointwise. If profiles are fixed and finitely many boundary cells are omitted, then the scaled differences of radii converge uniformly in $C^1$ to the solution of the linearized focusing equation with forcing $-Ar_*s_x$ on the plateaus. Indeed, after scaling by $h^{-2}$, freeze the smooth factors on each cell. The full-cell mean above is exact; the cumulative primitive of the residual tends uniformly to zero (including any final partial cell and finitely many omitted boundary cells). Integrating the residual with the Volterra kernel, and once with its time derivative, proves convergence by bounded propagation. This reasoning gives uniform convergence for compact parameter sets with uniform Lipschitz bounds. It does not replace the exact physical equations by approximate waves.

\section{A rank-five physical family}\label{sec:fivelower}
\begin{proof}[Necessity of five observations]
Let $X=\diag(1,-1)$, $Y=\begin{pmatrix}0&1\\1&0\end{pmatrix}$. Choose $a>0$ small (depending on $R$). Use a background $Q_*$ with an excursion from zero to $a$, a plateau and a return to zero, followed by an imaginary excursion to $ia$ and back. More explicitly, on consecutive eighths of the interval use $0,aP,a,a(1-P),iaP,ia,ia(1-P),0$ with local coordinate in each eighth. The compact $C^2$ background satisfies $\norm{Q_*''}_2\leq R/4$ by taking $a$ sufficiently small. The three plateau intervals $B_1=[0,1/8]$, $B_2=[1/4,3/8]$, $B_3=[5/8,3/4]$ have background weights
\[
 S_1=I,\quad S_2=e^{-2aX},\quad S_3=e^{-2aY},
\]
which are linearly independent in the real symmetric $2\times2$ matrices: their coordinates in $(I,X,Y)$ have determinant $\sinh^2(2a)>0$. The final eighth is split into the consecutive $B_4=[7/8,15/16]$, $B_5=[15/16,1]$. On each of the first three plateaus choose a positive nonzero bump $\psi_j$ proportional to a rescaled $p$ with $\psi_j,\psi_j'$ zero at its ends. Scale it so that $d_j=-\psi_j''/r_*$ has modulus $\leq1/4$. For the last two plateaus set $d_j=1/4$ there. Extend all $d_j$ by zero. For $x\in\R^5$, $\norm x_2\leq1$, use $s_x=1+\sum x_jd_j$ on the union of the plateaus in \eqref{eq:hidden}. Supports are disjoint. Omit any fine cell not wholly contained in a plateau. The physical pulses $Q_{h,x}=Q_*+q_h$ have the same recorder data at every node, and $F_{h,x}(1)=I$ since each background excursion retraces and each added cell returns its shear factor to identity.

By the averaging observation, $(r_{h,x}-r_*)/h^2$ converges uniformly with its derivative to $y_x$ solving $y_x''+e_*y_x=-Ar_*s_x$ on the plateaus (zero forcing elsewhere), with zero initial data. The affine response in $x$ has first three columns $y_j=A\psi_j$, with no endpoint contribution. Within each hidden cell the shear factor is $F_{h,x}=e^{q_hX}F_*$; outside the cells it equals $F_*$. In the integral $\Gamma$, the correction linear in $q_h$ is $O(h^3)$ globally: $q_h=V_h+V_h'/\gamma$, $V_h$ vanishes at cell ends and is $O(h^3)$, while the background shear is constant there and $|(r_{h,x}^{-2})'|$ is bounded. The quadratic remainder is $O(h^4)$. Consequently
\begin{equation}
 h^{-2}(\Gamma_{h,x}-\Gamma_*)\longrightarrow-2\int r_*^{-3}y_x S_*\dd u.\label{eq:fivegamma}
\end{equation}
Use five output coordinates consisting of the three independent components of the symmetric $\Gamma$ in a fixed basis and the two endpoints $r'(1),r(1)$. Their normalized limit is an affine map with invertible linear part. The first three columns have a nonsingular upper block by the independence of $S_1,S_2,S_3$ and the strictly positive coefficients $2A\int r_*^{-3}\psi_j$. The last two endpoint columns are $-A/4$ times $(\int_{B_j}r_*,\int_{B_j}(1-u)r_*)$. Their determinant is nonzero, since $\int_{B_4}\int_{B_5} r_*(u)r_*(v)(v-u)\dd v\dd u>0$. In this coordinate order the linear part has the block form
\[
 \mathsf L_5=\begin{pmatrix}\mathsf G&*\\0&\mathsf E\end{pmatrix},
 \qquad \mathsf G\in\R^{3\times3},\quad\mathsf E\in\R^{2\times2},
 \qquad \det\mathsf G\ne0,\quad\det\mathsf E\ne0,
\]
where $\mathsf G$ consists of the first three integral-response columns and $\mathsf E$ of the last two endpoint-response columns. Thus $\det\mathsf L_5=\det\mathsf G\det\mathsf E\ne0$. The convergence is uniform in $x$; hence every antipodal pair on $S^4$ has five-coordinate separation at least $c h^2$ for all sufficiently large $N$. Formula \eqref{eq:M} with $F(1)=I$ recovers the five coordinates by bounded operations from the transfer ($r\geq7/8$, $\Gamma$ bounded), so the transfers also differ by at least $c h^2$.

At the common recorder datum, any list of at most four continuous real radius observations composed with $x\mapsto r_{h,x}$ gives a continuous map $S^4\to\R^4$ (pad with zero coordinates). Radius dependence on $x$ is continuous in $C^1$ by the Volterra equation. The Borsuk--Ulam theorem \cite{Matousek2003} identifies some antipodal pair. Their data are exactly equal and their transfers differ by at least $cN^{-2}$. Half this difference lower bounds the worst error of every estimator. This proves the minimality in Theorem~\ref{thm:main}(1), uniformly over the allowed data-dependent measurement rules. The argument does not apply to discontinuous encodings or to directly measuring the target.
\end{proof}

\section{A uniform fourth-root lower bound}\label{sec:fourlower}
We now prove the necessity in Theorem~\ref{thm:main}(2), including predetermined nonlinear continuous radius functionals. Unlike the preceding argument, the constant must be uniform as their number increases. Grant the two exact endpoint radius observations for free; write $m$ for the number of other predetermined values. Set $k=m+3$, $d=2k$, $h=1/N$, and suppose initially that $N\geq C_0d^3$ for a sufficiently large constant $C_0=C_0(R,\gamma)$. Write $\ell=h\lfloor N/(3d)\rfloor$; then $1/(6d)\leq\ell\leq1/(3d)$. Use $d$ adjacent slots, each of length $3\ell$, on the fine grid, followed by a zero background if needed.

In slot $j$ the real background ramps with $P$ to $\sigma_ja$ ($\sigma_j\in\{-1,1\}$), holds over the central plateau of length $\ell$, and ramps down, where $a=R\ell^2/240$. Then $\norm{Q_*''}_2\leq R/4$ since $|P''|\leq60$. All $2^d$ sign backgrounds have the same $e_*=|Q_*'|^2$, hence exactly the same $r_*$. On plateau $j$ define
\[
 \psi_j=\frac{\ell^2}{8L_2}p((u-u_j^{\rm left})/\ell),\quad
 d_j=-\psi_j''/r_*,\quad L_2=116/35,
\]
with zero extension. The polynomial derivative bounds $|p''|\leq L_2$, $|p'''|\leq192/5$ follow, for example, by Bernstein coefficients. Thus $|d_j|\leq1/4$, $|d_j'|\leq C/\ell$ inside the plateau. Put $d_x=\sum x_j d_j$ with $x\in[-1,1]^d$, and use $s_x=1+d_x$ in \eqref{eq:hidden} (all central plateaus align to cells). The physical radius $r_x$ is independent of the background signs for every $x$, the recorder data are independent of $x$ for each fixed sign background, and $F_{\sigma,x}(1)=I$ because the entire shear primitive is real.

\begin{lemma}[Uniform signed radius response]\label{lem:uniform}
Let $\rho_x=r_x^{-2}$, $q_x$ be the hidden shear primitive and $y_0=2A\sum x_j\psi_j$. Uniformly in $x,d$ and background signs,
\begin{equation}
 \norm{h^{-2}(\rho_x\cosh(2q_x)-\rho_{-x}\cosh(2q_{-x}))+2r_*^{-3}y_0}_\infty
 \leq C h/\ell.\label{eq:uniform}
\end{equation}
\end{lemma}
\begin{proof}
As in Section~\ref{sec:hidden}, $\norm{r_{\pm x}-r_*}_\infty\leq C h^2$ uniformly: the added focusing energy in \eqref{eq:energy} is pointwise $O(h^2)$ independently of the number of cells. Subtract the two exact radius equations and divide by $h^2$. The result $y=(r_x-r_{-x})/h^2$ satisfies
\[
 y''+e_*y=-2c_0^2r_* d_x(u_i^{\rm mid})(p''+\gamma h p')^2+O(h^2)
\]
on plateau cells, with zero initial data and the forcing zero off those cells (the error is globally bounded). The proposed comparison $y_0$ satisfies $y_0''+e_*y_0=-2A r_*d_x$ exactly, since $e_*=0$ on its support. On full cells use the exact mean $M_2+\gamma^2h^2M_1$. Freezing $r_*d_x$ at the midpoint costs at most $C h/\ell$ in the integral over any union of complete cells: its derivative is bounded by $C/\ell$ and the total length is at most one. A final partial cell costs $O(h)$. The additional $O(h^2)$ forcing and the mean discrepancy are smaller than $C h/\ell$. Thus the primitive of the forcing difference is uniformly bounded by $C h/\ell$ (including the gaps). Double integration and the Volterra equation with $\int e_*\leq1/4$ imply $\norm{y-y_0}_\infty\leq C h/\ell$. Taylor expansion of $r^{-2}$ on $[7/8,1]$ gives the same bound for $h^{-2}(\rho_x-\rho_{-x})+2r_*^{-3}y_0$. Finally $|q_x|\leq C h^2$, so the additional cosh factors contribute only $O(h^2)$ after division by $h^2$. This proves \eqref{eq:uniform}. The constants used in this proof are independent of $d,x$ and of any observation map.
\end{proof}

\begin{lemma}[Dense odd parameterization]\label{lem:dense}
There is an odd continuous map from $S^{k-1}$ to $[-1,1]^{2k}$ whose image has $\sum_j|x_j|\geq k$.
\end{lemma}
\begin{proof}
Identify the sphere with the boundary of the $k$-cube by radial projection. For a cube-boundary point $z$ take $P_z(t)=\sum_{i=0}^{k-1}z_{i+1}t^i$ and evaluate it at $t_j=j/(2k)$. Let $\tau(z)$ be the $k$th smallest absolute evaluation. It is strictly positive because a nonzero polynomial of degree at most $k-1$ cannot vanish at $k$ distinct points. It is continuous and even. Put $x_j=\max(-1,\min(1,P_z(t_j)/\tau(z)))$. This is odd and continuous and at least $k+1$ components have modulus one. No inverse-Vandermonde bound is required.
\end{proof}

\begin{proof}[Predetermined lower bound]
Compose the map of Lemma~\ref{lem:dense} with the common radius history and the $m$ predetermined observations and two endpoints. This is a continuous map $S^{k-1}\to\R^{m+2}=\R^{k-1}$, independent of background signs. Borsuk--Ulam yields $x,-x$ with identical radius data and $\sum|x_j|\geq d/2$. Now choose $\sigma_j$ to be the sign of $x_j$ (arbitrary at zero). We compare the pair $x,-x$ within this sign background, and also within the opposite sign background. Predetermined observations permit this step: the radius maps do not see the signs. We do \emph{not} require recorder equality between different sign backgrounds.

Let $\Delta_\sigma$ be the difference at $x,-x$ of the $X$ coordinate of $\Gamma$ in the sign background. Since $Q$ is real, this coordinate is $-\int\rho\sinh(2Q)$. By the exact addition formula,
\[
 \frac{\Delta_\sigma-\Delta_{-\sigma}}{h^2}
 =-2\sum_{j=1}^d\sigma_j\int_{\text{slot }j}\sinh(2Q_*^+)\,
 \frac{\rho_x\cosh(2q_x)-\rho_{-x}\cosh(2q_{-x})}{h^2}\dd u,
\]
where $Q_*^+$ is the nonnegative background. On inserting \eqref{eq:uniform}, the main term is
\[
 8A\sinh(2a)\sum_j|x_j|\int_{B_j}r_*^{-3}\psi_j\dd u
 \ \geq\ c\sinh(2a)d\ell^3.
\]
The error is at most $C\sinh(2a)dh$ because each slot has length $3\ell$. For $N\geq C_0 d^3$, enlarge the constant $C_0$ so that this is at most half the main term. Indeed the ratio is bounded by $C h/\ell^3\leq 216C d^3/N$, with $C$ independent of $d$ and of the observation maps. At least one of the two sign backgrounds then has $|\Delta_\sigma|\geq c h^2 a d\ell^3\geq c h^2/d^4$. In that single background the two physical waves share every recorder and auxiliary datum exactly. Their endpoints agree; $F(1)=I$ for both. Thus the upper-right block of \eqref{eq:M} separates by at least $(7/8)|\Delta_\sigma|$. Every estimator must have worst error at least half the transfer separation. We have proved
\begin{equation}
 \mathcal E(N,m,0)\geq\frac{c}{N^2(m+3)^4},\qquad N\geq C_1(m+3)^3.\label{eq:lower}
\end{equation}
The constants are independent of the chosen continuous functionals, including lists which vary with $N$. If the worst error is $O(N^{-3})$ along any sequence with the displayed threshold, \eqref{eq:lower} forces $m+3=\Omega(N^{1/4})$. Off the threshold, $m+3>c N^{1/3}$ already. This proves the required necessity even when endpoints are free. Combined with Section~\ref{sec:sketch}, it proves the order of the optimal predetermined count. The lower bound is analytic and uniform; locating an individual antipodal pair for an arbitrary observation map is not part of the construction algorithm.
\end{proof}

\section{Unavoidable sampling and noise floors}\label{sec:floor}
\begin{proof}[Theorem~\ref{thm:main}(3)]
We give two actual vacuum mirror pairs with identical entire radii. They therefore survive any allowed auxiliary observation protocol, including a data-dependent selection. Write $p$ as above and $g_0(t)=(2t-1)p(t)$. For each uniform recorder cell let
\[
 V_\pm=c\gamma h^3(p\pm i g_0)(t),\qquad Q_\pm=V_\pm+V_\pm'/\gamma.
\]
Take $c>0$ sufficiently small depending on $R,\gamma$; the compact $C^2$ derivative prior follows by scaling exactly as in \eqref{eq:hidden}. The recorder values and derivatives are zero at all nodes; conjugation preserves the exact focusing energy. The signed integral of the shear primitive's trajectory is
\begin{align*}
 \int_0^1\Im(\overline{Q_+}Q_+')\dd u
 &= c^2 N h^4\left(6M_1+2\gamma^2h^2\int_0^1p^2\dd t\right)\\
 &\geq6c^2M_1h^3.
\end{align*}
Indeed $\int(p'g_0''-g_0'p'')=6\int(p')^2$, $\int(pg_0'-g_0p')=2\int p^2$; the mixed terms integrate to zero. Both primitives vanish at endpoints. In the ordered integral expansion for $F(1)$ the first term is zero, the second term has skew component equal to the above integral times $J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix}$, and scalar part zero: $\cC(z)\cC(y)$ has scalar part $\Re(\bar y z)$ and skew coefficient $\Im(\bar y z)$. Since $\int|Q_+'|\leq C_\gamma c h$, the sum of orders three and higher has norm at most $C_\gamma c^3h^3$. Decrease $c$ once, independent of $h$, to make it less than half the positive second-order lower bound. The skew coefficient of the actual $F(1)$ is therefore $\geq c' h^3$. The reflected pulse satisfies $F_-=X F_+ X$, so it has the opposite skew coefficient. Their rest-position transfer blocks differ by at least $c''h^3$ ($r\geq7/8$). This proves the sampling floor for every $N$ in the stated uniform class, even if all radius values are exact.

For the deterministic noise floor, use instead $Q_\pm=\alpha p\pm i\beta g_0$ on $[0,1]$. Fix $\alpha>0$ small depending on $R$, and let $\beta=c_1\eta$ with $c_1>0$ sufficiently small depending on $R,\gamma$. The class bound holds for $\eta\leq R$. By convolution, the imaginary recorder response has sup norm at most $\beta\norm{g_0}_\infty$ and its derivative at most $2\gamma\beta\norm{g_0}_\infty$. Thus the common real midpoint recorder data are within the error bound at \emph{all} times. The exact radii coincide. Write the plus shear propagator $F=e^{\alpha pX}U$. Then $U'=\beta g_0'e^{-\alpha pX}Ye^{\alpha pX}U$. Its first interaction term has skew coefficient $\beta\int g_0'\sinh(2\alpha p)>0$. For every integer $j\geq1$, integration by parts gives
\[
 \int g_0'p^j=\frac{2j}{j+1}\int p^{j+1}>0.
\]
The hyperbolic sine series yields a lower bound $2\alpha\beta\int p^2$. The remaining interaction series is $O(\beta^2)$ uniformly. Choose $c_1$ so this is less than half the lower for all $\eta\leq R$. Since $p(1)=0$, the actual terminal $F=U$ has a skew coefficient of order at least $\eta$, and the reflected endpoint has its opposite. This gives a worst error $\geq c_2\eta$ for any sampling count and allowed radius observations. Taking the maximum of the two lower bounds proves $\Omega(N^{-3}+\eta)$. Sections~\ref{sec:fiveupper} and \ref{sec:sketch} give matching upper orders with their specified auxiliary data.
\end{proof}

\section{Normalized noisy auxiliary measurements}\label{sec:normalized}
Exact real output count is not a precision budget. We now impose additional restrictions, distinct from the exact auxiliary data model. Every auxiliary query has range in $[-1,1]$ on the physical radius class and its scalar output is perturbed by an arbitrary additive error of absolute value at most $\delta$, where $0\leq\delta<1$. Where specified, each query is also $1$-Lipschitz for the radius distance
\[
 d_1(r,\widetilde r)=\norm{r-\widetilde r}_\infty+\norm{r'-\widetilde r'}_\infty.
\]
These bounds apply to each query at every fixed history, not to the complete transcript. For the noise-floor lower bound only, we also allow finitely many sequential queries, each selected using the recorder and previous noisy outputs, without a continuity condition on the selection rule. The batch count theorem is unchanged. The exact recorder case means $\eta=0$; $\delta$ is a separate error parameter. Normalized nonlinear noisy information has been studied abstractly in \cite{KriegEtAl2026}. Here we use an exact physical pair and a scale-dependent normalization of the multiresolution measurements.

\begin{theorem}[Normalized auxiliary data]\label{thm:normalizedbatch}
Fix $R,\gamma$ as before.
\begin{enumerate}
\item For $1$-Lipschitz bounded auxiliary queries, even an unrestricted finite number of sequential, record-dependent queries cannot beat worst error of order
\begin{equation}\label{eq:noisyfloor}
 N^{-3}+\min(\delta,N^{-2})
\end{equation}
when the recorder is exact. Five appropriately normalized record-dependent batch queries (or ignoring their outputs at large noise) attain this order.
\item A predetermined batch of $O(N^{1/4})$ bounded $1$-Lipschitz queries gives worst error $O(N^{-3}+\eta+\delta)$ for either recorder protocol, with $\delta$ a uniform \emph{per-value} bound, not a bound on the sum of errors. This includes $\delta=0$.
\end{enumerate}
\end{theorem}

\begin{proof}[Noise floor and five measurements]
Use the hidden real waves of \eqref{eq:hidden} on all $N$ cells with zero background and constant $s=\theta\in[0,1]$, including the zero wave at $\theta=0$. The upper class bound still holds, since scaling a pulse by $\sqrt\theta$ only decreases its norm. Both recorder channels vanish at every node and $F(1)=I$. The exact energy is $\theta c_0^2h^2(p''+\gamma h p')^2$ on each cell, $h=1/N$. Define $U=c_0^2(M_2+\gamma^2M_1)>0$. Integration of the focusing equation and $7/8\leq r_\theta\leq1$ give
\begin{equation}\label{eq:scaledenergy}
 d_1(r_\theta,1)\leq2U\theta h^2,\qquad
 -r_\theta'(1)\geq(7/8)c_0^2M_2\theta h^2.
\end{equation}
The first estimate uses the exact integrated energy, which is $\theta c_0^2h^2(M_2+\gamma^2h^2M_1)$. For $\delta>0$ choose $\theta=\min(1,\delta/(Uh^2))$. Every allowed scalar query differs by at most $2\delta$ between these two radii. At every stage give their midpoint as the common noisy output; this defines a legitimate transcript for both waves by induction, irrespective of the next query selection. The lower-left block of \eqref{eq:M} is $r'(1)I$, so the physical transfer difference is at least the second quantity in \eqref{eq:scaledenergy}. This proves the $c\min(\delta,h^2)$ lower bound even with unlimited finite queries; the independent mirror-wave sampling floor gives the other term of \eqref{eq:noisyfloor} (also when $\delta=0$).

For the upper bound, any weight $k$ with $\norm k_1\leq1$ gives a normalized query
\begin{equation}\label{eq:normalquery}
 \lambda_k(r)=\tfrac13\int (r^{-2}-1)k\dd u.
\end{equation}
Indeed $0\leq r^{-2}-1\leq15/49$, and the derivative of $r^{-2}$ in absolute value on the physical radius range is at most $1024/343<3$. Hence $|\lambda_k|\leq1$ and $\lambda_k$ is $1$-Lipschitz even for the sup norm. The endpoint queries $r(1)$ and $r'(1)$ already meet both restrictions. For the three entries of $G_*$ in \eqref{eq:five}, choose $k=(S_*)_{ab}/3$, since $\norm{S_*}_\infty\leq e^{2R}\leq e<3$. Then \eqref{eq:normalquery}, after undoing its known scale and offset, yields each entry of $G_*$ with error at most $9\delta$. The hybrid estimate gives $C(h^3+\eta+\delta)$. For $\eta=0$ there is also a no-auxiliary upper bound $C h^2$: Lemma~\ref{lem:split} and its proof give $\norm g_\infty+\norm J_\infty\leq C \Qrec$, with $D(1)=J(1)$ because $q(1)=0$. Thus the endpoint differences and the weighted integral in \eqref{eq:hybrid} are $O(\Qrec)$, and Lemma~\ref{lem:rec} gives $\Qrec=O(h^2)$. Choose the better of the two designs using the known error bound. This proves (1).
\end{proof}

\begin{proof}[Uniform per-value noise in the predetermined sketch]
Retain exactly the levels, matrices and count of Section~\ref{sec:sketch}. Normalize the $2b$ coarse queries by taking $k=\sqrt b\,\phi$ in \eqref{eq:normalquery} for each orthonormal coarse function $\phi$ supported on a single coarse cell of length $1/b$. Cauchy--Schwarz gives $\norm k_1\leq1$. Undoing the known normalization, a compatible pair of pulses has coarse coefficient difference at most $6\delta/\sqrt b$ per coordinate and thus $L^2$ norm at most $6\sqrt2\delta$. Its pairing with a bounded $T$ costs $C\delta$.

At detail level $j=J+l$ write $n_j=2b2^l$ and $k_l$ for the number of sketch rows. For a row $a_i$ of $A_l$, the weight $\sum_v (a_i)_v\phi_v$ in the orthonormal detail basis has $L^2$ norm $\norm{a_i}_2\leq\norm{A_l}\leq2\sqrt{n_j}$. Divide the weight by $2\sqrt{n_j}$ and use \eqref{eq:normalquery}; it has $L^1$ norm at most one. Undo the known normalization and constant offset. A compatible pair then obeys
\[
 \norm{A_l d_jg}_2\leq12\sqrt{n_j k_l}\,\delta\leq12n_j\delta.
\]
Using the sparse sketch inequality \eqref{eq:sketch}, the extra term in the detail bound is $24 n_j\delta$ in place of the original sum budget. The pairing of that term with $d_jT$ is at most $C\delta n_j(2^{-j})^2=C\delta 2^{-j}$. The sum over all measured levels is bounded by $C\delta/b\leq C\delta$. The other terms in the original multiresolution proof are unchanged. Endpoints cost another $C\delta$. Consequently the same feasible-diameter argument now gives
\[
 \norm{\M_1-\M_2}\leq C(D_0+\Qrec/b^4+\delta)\leq C(D_0+\delta).
\]
All query choices are fixed independently of recorder data. This proves (2); the coefficient normalization, rather than dividing a global error allowance by the number of measurements, is essential.
\end{proof}

\section{A uniform observation-budget and noise frontier}\label{sec:frontier}
The preceding results can be combined for arbitrary budgets, not only for the budget that achieves cubic accuracy. Let $h=N^{-1}$, $D_0=h^3+\eta$, and define the recorder-dependent scale
\begin{equation}\label{eq:scale49}
 U=\begin{cases}h^2+\eta^{2/3},&V\text{ alone},\\h^2+\eta,&(V,v)\text{ paired}.\end{cases}
\end{equation}
For $m\geq0$ let $e_m^{\mathrm{cont}}(N,\eta)$ denote the minimax transfer error with at most $m$ predetermined continuous auxiliary radius functionals and exact auxiliary outputs. Let $e_m^{\mathrm{Lip}}(N,\eta,\delta)$ denote the corresponding error for the bounded $1$-Lipschitz queries of Section~\ref{sec:normalized} with per-value error at most $\delta$. Both budgets include any endpoint queries. Arguments are suppressed below. As before the recorder has $N+1$ uniform nodes, $N$ even, and the auxiliary map may depend on $N$ and the known noise bounds but not on observed recorder data.
\begin{theorem}[Uniform budget frontier]\label{thm:frontier}
For $0\leq\eta\leq R$ and exact auxiliary data, among continuous predetermined batches,
\begin{equation}\label{eq:frontierexact}
 e_m^{\mathrm{cont}}\asymp_{R,\gamma}D_0+\frac{U}{(m+1)^4}.
\end{equation}
For the bounded $1$-Lipschitz auxiliary queries of Section~\ref{sec:normalized}, with per-value absolute noise $0\leq\delta<1$, the corresponding minimax error satisfies
\begin{equation}\label{eq:frontiernoisy}
 e_m^{\mathrm{Lip}}\asymp_{R,\gamma}D_0+\frac{U}{(m+1)^4}+\min(\delta,U).
\end{equation}
Here the comparison constants are independent of $N,m,\eta,\delta$. At $m=0$ the actual minimax error is independent of $\delta$; the extra term in \eqref{eq:frontiernoisy} is at most $U$ and does not change this constant-factor comparison. No count or error guarantee for discontinuously branching sequential batches is asserted by these formulas. In particular, at exact recorder data the transition to the cubic floor occurs at $m\asymp N^{1/4}$.
\end{theorem}
\begin{proof}
For the upper bound use Lemma~\ref{lem:rec}: $E\leq C D_0$ and $\Qrec\leq C U$ in both protocols. For $V$ alone, $\Qrec=Q_b=O(D_0^{2/3})$ and $(h^3+\eta)^{2/3}\leq h^2+\eta^{2/3}$. For paired data, use $\Qrec\leq2Rh^2+2(1+\gamma^{-1})\eta\leq C(h^2+\eta)$ directly. The estimates in the proof of Lemma~\ref{lem:split} give $\norm g_\infty+\norm J_\infty\leq C \Qrec$. With $q(1)=0$, the endpoint $D(1)=J(1)$, hence $|\delta r(1)|+|\delta r'(1)|\leq C \Qrec$. Formula \eqref{eq:hybrid} therefore gives a zero-auxiliary diameter $C(D_0+U)$.

In the multiresolution proof of \eqref{eq:upper}, the choice $b^4\geq N$ was used only to reach the cubic accuracy in the last step. For any dyadic $b=2^J\geq1$, use $L=\lceil J/7\rceil$ and the very same levels and row counts. The derivation of the pairing estimate, including its tail, is unchanged. The normalization in Section~\ref{sec:normalized} also applies at each such $b$: its coarse noise cost is $C\delta$, the sum of detail noise costs is bounded by $C\delta/b$, and its endpoint cost is $C\delta$. The resulting count is at most $8194b+2$ and the error is $C(D_0+U b^{-4}+\delta)$. For $m\geq8196$ take the largest dyadic $b$ with $8194b+2\leq m$, so that $b\geq c(m+1)$. For smaller $m$ use the zero-auxiliary bound, absorbing the fixed factor $8196^4$ into the uniform constant. Taking the better of the design and the zero-auxiliary bound proves the upper bound of \eqref{eq:frontiernoisy}. Its $\delta=0$ specialization proves the upper bound of \eqref{eq:frontierexact} even when unnormalized continuous queries are allowed.

For the lower bound, the mirror constructions give $cD_0$ even with exact full radius data. In the signed-library proof \eqref{eq:lower}, grant both endpoints for free and count all $m$ permitted queries as other queries. Its collision is also admissible at nonzero noise. When $N\geq C_1(m+3)^3$ it gives $c h^2/(m+3)^4$. Otherwise $N/(m+3)^4\leq C_1$, so $h^2/(m+3)^4\leq C_1h^3$, already covered by the mirror floor. The constants in this argument remain uniform at all budgets.

For $V$ alone and $\eta>0$, a second use of the signed library is needed. Its construction with an even fine cell count $n$ instead of $N$ is an exact admissible physical family, whether or not its cell boundaries align with the actual recorder grid. To choose $n$ explicitly, set
\[
 K_{\mathrm V}=c_0\gamma\sqrt{5/4}\norm p_\infty,\qquad
 \kappa_{\mathrm g}=\max\{1,K_{\mathrm V}^{1/3}\},\qquad
 n=2\left\lceil\frac{\kappa_{\mathrm g}\eta^{-1/3}}2\right\rceil.
\]
Then $n$ is even and, since $0<\eta\leq R$,
\[
 \kappa_{\mathrm g}\eta^{-1/3}\leq n
 \leq(\kappa_{\mathrm g}+2R^{1/3})\eta^{-1/3},\qquad
 K_{\mathrm V}n^{-3}\leq\eta.
\]
Each hidden recorder increment in \eqref{eq:hidden} therefore has sup norm at most $\eta$. All comparison constants depend only on $R,\gamma$. Predetermined auxiliary queries on the $N$-node problem restrict to continuous functions on this new library. Apply the same Borsuk--Ulam argument and choose the background signs only after its radius collision. In the chosen background use the background recorder values at the original $N+1$ nodes as common noisy data for the two waves. They are legitimate because the bound holds at every time. No equality of recorder values across different backgrounds is required. If $n\geq C_1(m+3)^3$, the resulting transfer separation yields $c n^{-2}/(m+3)^4\geq c'\eta^{2/3}/(m+3)^4$. Off that threshold, the displayed two-sided comparison gives $\eta^{2/3}/(m+3)^4\leq C n^{-2}/(m+3)^4\leq C C_1 n^{-3}\leq C\eta$, already covered. Thus the additional $\eta^{2/3}$ contribution to $U$ is obtained. For the paired protocol the additional $\eta$ contribution to $U/(m+1)^4$ is covered directly by the mirror floor; no claim is made that the $V$-alone noise library has a sufficiently small derivative signal for paired data. Since $(m+3)^4\leq81(m+1)^4$, taking the maximum of these lower bounds proves \eqref{eq:frontierexact}.

Finally, in the Lipschitz-normalized model the common-midpoint construction in \eqref{eq:scaledenergy} gives a lower bound $c\min(\delta,h^2)$ irrespective of the number of queries. For the $V$-alone protocol with $\eta>0$, repeat that construction with the $n$ just chosen, on all $n$ cells with zero background. The entire recorder increment remains at most $\eta$ for every scaling parameter $\theta\in[0,1]$, so that the zero recorder is a common noisy record on the actual grid. The estimate \eqref{eq:scaledenergy} holds with $h$ replaced by $n^{-1}$; choosing $\theta=\min(1,\delta n^2/U_0)$ with $U_0=c_0^2(M_2+\gamma^2 M_1)$ gives $c\min(\delta,n^{-2})\geq c'\min(\delta,\eta^{2/3})$. For paired data, $\min(\delta,h^2+\eta)\leq\min(\delta,h^2)+\eta$. Using $\min(\delta,a+b)\leq\min(\delta,a)+\min(\delta,b)$ and the mirror floor, the maximum of the individual lower bounds controls a fixed fraction of their sum, proving \eqref{eq:frontiernoisy}. All witnesses are physical pulses; the fine noise grid is a construction parameter, not a new measurement grid. The auxiliary lower bounds assume deterministic worst-case errors and a fixed Lipschitz normalization, not stochastic noise or arbitrary gain.
\end{proof}

\section{Conclusions and scope}
The results separate continuous batch selection before and after the recorder is known. The minimum of five holds for all sufficiently large even $N$ in the uniform cubic-accuracy sense, not for every small $N$ or every prescribed error constant. The predetermined count is an asymptotic order, not an exact finite optimum. The Lipschitz-normalized noise floor concerns the stated deterministic noise and metric on radius histories. All proofs use the classical vacuum equations as inputs, calibrated affine time and an oriented parallel screen, and require a positive common Rosen chart. We do not claim a derivation of gravity, a statement for generic spacetimes, or recovery from raw noisy curvature samples. The two-stage measurements may require storage or a second acquisition; efficient inverse algorithms and large certified sketch matrices are not provided. Sequential branching is discussed only as a separate problem in the companion draft, and no result in this manuscript depends on its adaptive topological input.

\paragraph{Computational record and disclosure.} The internal research archive REL-02-R42 contains rational interval ODE checks for 24 explicit mirror pulse conditions. These illustrate the sampling floor, not the arbitrary-functional collision. The internal R50 revision records the response to an AI-based review conducted in a separate conversation; the review identified an intermediate inequality that was corrected. R51 rechecked the response. The budget frontier uses the same physical constructions with an explicitly chosen noise-scale grid. Finite computational checks do not certify every analytic step.

\paragraph{AI use and author verification.} This manuscript is primarily AI-generated, including mathematical development, drafting, computational checks, and AI-based review. The author has reviewed the manuscript, considers its scientific content reasonably correct and meaningful, and has made a good-faith check of the prior literature. The author understands some of the proofs; this is not independent verification of all proofs. No independent human expert peer review or formal proof certification has been completed. Literature comparison is targeted rather than exhaustive; priority is not established.

\paragraph{Funding and competing interests.} The author declares no research funding and no competing interests.

\end{document}